\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.2in,top=1.16in,bottom=1.16in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two quasicrystals, golden triangles and Ramanujan's tau function},
 pdfauthor={D. Corradetti},pdfsubject={Model sets, Hilbert theta series and triangle moments}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathfrak H}
\newcommand{\OO}{\mathcal O}
\newcommand{\I}{\mathbb I}
\newcommand{\G}{G}
\newcommand{\E}{C}
\newcommand{\ph}{\varphi}
\newcommand{\N}{\mathrm N}

\newcommand{\inner}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dens}{dens}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\radial}{Rad}
\title[Two quasicrystals and Ramanujan's tau function]{Two quasicrystals, golden triangles\\ and Ramanujan's \texorpdfstring{$\tau$}{tau} function}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\begin{document}
\begin{abstract}
We construct two eight-dimensional quasicrystals with the same central and averaged shelling and the same powder diffraction for every common ball window centred at zero. For a closed unit window a golden triangle occurs with positive frequency in one and is forbidden in the other. We associate an integer to a marked triangle by taking the field norm of twice the scalar product of its two sides at the marked vertex. On pairs of shells the difference of the second moments of this integer has rank one. After grouping the shells by height, the two factors are the coefficients of Ramanujan's discriminant form. After a radial correction, either quasicrystal alone determines each value of the tau function inside a ball of radius growing at most linearly with the index.
\end{abstract}
\maketitle

\section{Introduction and motivations}\label{sec:intro}

A regular pentagon of side one has five diagonals of length $\ph=(1+\sqrt5)/2$. Two diagonals issuing from the same vertex make an angle of $36^\circ$. On dividing their lengths by $\ph$, we obtain a triangle with sides $1,1,\ph^{-1}$. We shall encounter two point sets with identical mean neighbour counts at both distances. Only one of the sets contains the triangle.

The distinction has a simple origin. To count the neighbours of a point one needs the lengths of the vectors leaving it. To count the triangles one also needs the length of their difference. Over the golden integers the latter datum has a second real value. We shall use both values to attach an ordinary integer, possibly negative, to a triangle. Its square will lead to Ramanujan's function
\begin{equation}\label{eq:delta}
 \Delta(z)=q\prod_{j\geq1}(1-q^j)^{24}
           =\sum_{m\geq1}\tau(m)q^m,\qquad q=e^{2\pi iz}.
\end{equation}

The two sets come from familiar algebras. Let $\OO=\Z[\ph]$ and let $\I$ be the ring of icosians. One can double $\I$ in the sense of Cayley and Dickson, or first take the integral octonions of Coxeter and then allow coefficients in $\OO$. We denote the resulting orders by $\G$ and $\E$, respectively. Both have $240$ elements of norm one. In $\G$ these form two mutually orthogonal $600$-cells. In $\E$ they form the root system of $E_8$, with the roots scaled to length one. Figure~\ref{fig:projection} shows how much information can be lost even in a very symmetric projection.

\begin{figure}[tb]
\centering
\includegraphics[width=.94\linewidth]{shells.pdf}
\par\noindent\makebox[.47\linewidth]{$H_4\oplus H_4$}\makebox[.47\linewidth]{$E_8$}
\caption{\emph{The same $240$ projected points. A segment joins two points when their unit vectors make an angle of $36^\circ$ in eight dimensions. There are $1\,440$ such pairs on the left and none on the right. The common projection is described in Section~\ref{sub:projection}.}}\label{fig:projection}
\end{figure}

Here is the arithmetic statement. Write $n(x)$ for the squared length, $t(x,y)=n(x)+n(y)-n(x-y)$ and $\N$ for the signed norm of $\Q(\sqrt5)$ over $\Q$. For $\alpha=a+b\ph$ put $S(\alpha)=a+b$. The height $S(n(x))$ is a positive integer for $x\ne0$. Let
\begin{equation}\label{eq:marked}
 \mathcal T_L(m,k)=
 \sum_{\substack{x,y\in L\\ S(n(x))=m,\ S(n(y))=k\\
                  0,x,y\ \mathrm{noncollinear}}}
      \N\bigl(t(x,y)\bigr)^2,\qquad L=\G,\E .
\end{equation}
The two sides at the origin are ordered. No choice of coordinates or of an octonionic product enters the summand.

\begin{thm}\label{th:main}
For all positive integers $m,k$,
\begin{equation}\label{eq:main}
  \mathcal T_{\E}(m,k)-\mathcal T_{\G}(m,k)
        = 23\,040\,\tau(m)\tau(k).
\end{equation}
For $k=1$ the difference can be computed from the exact lengths in the two centred quasicrystals with closed unit windows, using only the points at distance at most $\ph\sqrt5\,m/2$ from the origin.
\end{thm}

The triangle of the pentagon distinguishes the two sets. The sum in \eqref{eq:marked} uses \emph{all} shapes with the prescribed heights. This distinction matters, since $\tau(m)$ changes sign. In Section~\ref{sec:finite} we obtain $\tau(2)=-24$ from the five nonzero shells of two patches of $46\,561$ points each.

The quadratic forms in this problem belong to the two classes studied by Maass~\cite{Maass}. Dummigan and Fretwell~\cite[Sec.~6]{DF} identify their separation in degree two and relate the corresponding theta lift to the Hilbert cusp form of parallel weight six. Harmonic theta series already relate $\tau$ to spherical designs~\cite{Pache}. The icosian formula of~\cite[Chap.~17]{Book} uses a quartic harmonic at each real place. Here we recover the same coefficients from triangle lengths, determine both moment kernels with their constants and pass to finite patches of aperiodic sets.

The geometric background is the icosian construction of quasicrystals~\cite{MP,MW}. We use the distinction between central and averaged shelling of Baake and Grimm~\cite{BG} and the formula for pattern frequencies of Deng and Moody~\cite{DM}. We first describe the orders and their radial data. We then pass from distances to triangles, prove the factorisation before taking the diagonal, and return to the quasicrystals. A final result identifies which higher representation numbers can be recovered by inflation.

\section{Two orders over the golden integers}\label{sec:orders}
The same arithmetic operation will be used twice. Multiplication by a unit expands one real embedding and contracts the other. In the first instance this gives a convenient positive integral form. In the second it allows us to move an entire shell into a given window.

\subsection{The two real values and the height}
Let $K=\Q(\sqrt5)$. We use the embedding for which $\ph>1$ and denote the other embedding by a prime. Thus $\ph'=-\ph^{-1}$. We have
\begin{equation}\label{eq:height}
 \N(a+b\ph)=a^2+ab-b^2,\qquad
 \kappa=\frac{\ph}{\sqrt5},\qquad S(\alpha)=\Tr_{K/\Q}(\kappa\alpha).
\end{equation}
Both $\kappa$ and $\kappa'$ are positive, $\kappa\kappa'=1/5$, and $\kappa\OO$ is the inverse different. Shell indices lie in $\OO$. We write $\alpha\gg0$ when both values are positive. The elements $1$ and $\xi=\ph^{-1}$ are an integral basis of $\OO$ and satisfy
\begin{equation}\label{eq:orthbasis}
 S(1)=S(\xi^2)=1,\qquad S(\xi)=0,\qquad
 \N(m+b\xi)=m^2-mb-b^2 .
\end{equation}
In particular the only totally positive elements of $\OO$ of height one are $1$ and $\xi^2$. For fixed $m>0$ only finitely many $b$ make $m+b\xi$ totally positive.

For a quadratic $\OO$-module $L$ write $B(x,y)=t(x,y)$ for the polar form of $n$, so that $B(x,x)=2n(x)$. The Euclidean scalar product in each real space is half the corresponding polar form. We use $x'$ for the image of $x$ under the second embedding, independently of any conjugation in the algebra. If $B$ is unimodular over $\OO$ and $n(L)\subset\OO$, then
\begin{equation}\label{eq:integral}
 (x,y)_{\Z}=S(B(x,y))
\end{equation}
makes $L$ an even unimodular $\Z$-lattice. Indeed, testing integrality against every $\OO$-multiple of $y$ shows that $\kappa B(x,L)$ must lie in the inverse different, or equivalently that $B(x,L)\subset\OO$. The form \eqref{eq:integral} is positive definite when $n$ is positive definite at both places.

\subsection{The norm-one vectors}
In Hamilton's quaternions over $K$ take the icosian ring $\I$ with $\OO$-basis
\begin{equation}\label{eq:basis}
 1,\qquad i,\qquad \tfrac12(1+i+j+k),\qquad
 \tfrac12(-1+\xi i-\ph j).
\end{equation}
With $n(x)=x\overline x$, the polar Gram matrix in this basis is
\begin{equation}\label{eq:gram}
 \begin{pmatrix}
 2&0&1&-1\\0&2&1&\xi\\1&1&2&-1\\-1&\xi&-1&2
 \end{pmatrix},
 \qquad \det B=\ph^2 .
\end{equation}
Its norm-one elements form the binary icosahedral group $U$~\cite{CS,MP}. For later use, their coordinates are the permutations of $(\pm1,0,0,0)$, the sixteen vectors $(\pm1,\pm1,\pm1,\pm1)/2$, and the even permutations of $(0,\pm1,\pm\ph,\pm\xi)/2$, with independent signs.

Let $\mathcal C_0$ be the Coxeter order, whose polar lattice is $E_8$~\cite{Cox,CS}. We take the orders
\begin{equation}\label{eq:orders}
 \G=\I\oplus\I\ell,\quad n(a+b\ell)=n(a)+n(b),
 \qquad \E=\mathcal C_0\otimes_{\Z}\OO .
\end{equation}
The first is the icosian double of~\cite{Cor}. Both polar forms are unimodular over $\OO$. The lattice \eqref{eq:integral} is $E_8\perp E_8$ in either case. For $\G$ each icosian summand gives an even unimodular lattice of rank eight. For $\E$ the assertion follows from \eqref{eq:orthbasis} on writing $x=v+\xi w$, $v,w\in\mathcal C_0$.

If $n(a)+n(b)=1$ in the double and neither term is zero, both real values of $n(a)$ lie strictly between zero and one. Their product cannot be a positive integer. Thus the unit shell is $U\cup U\ell$. In $\E$, $S(n(v+\xi w))=n(v)+n(w)$, so exactly one of $v,w$ is a root and the other is zero when the height is one. The condition $n(x)=1$ selects $w=0$. This gives the two configurations of Figure~\ref{fig:projection}.

The group of isometries of each module acts transitively on its unit shell. We may use the two reflection groups of type $H_4$ and the interchange of the factors in $\G$, and the Weyl group of $E_8$ in $\E$. The same actions show that the second moment of every nonzero shell is scalar. More precisely, if
\begin{equation}\label{eq:notation}
 L_\alpha=\{x\in L:n(x)=\alpha\},\qquad r_L(\alpha)=|L_\alpha|,
\end{equation}
then for any $y$ in the first real space
\begin{equation}\label{eq:isotropic}
 \sum_{x\in L_\alpha}B(x,y)^2
    =\tfrac12 r_L(\alpha)\alpha\, n(y).
\end{equation}
Indeed, the second moment commutes with the irreducible reflection action in $\E$. In $\G$ the two diagonal blocks are scalar, the off-diagonal blocks vanish by sign change in one factor, and interchange makes the scalars equal. Taking the trace determines the common scalar. Conjugation gives the same formula at the second place.

\subsection{A common projection}\label{sub:projection}
Put $a=(1+\ph^2)^{-1/2}$ and $b=\ph a$. Take the following two vectors for each $u\in U$,
\begin{equation}\label{eq:shadow}
     (au,bv),\qquad (bu,-av).
\end{equation}
For $v=u$ this is an orthogonal change of coordinates on the two $600$-cells. For $v=u'$ it gives the unit shell of $\E$ up to isometry. To see the latter, let $t=2\inner{u}{w}$ with $u,w\in U$. The doubled scalar products of \eqref{eq:shadow} are
\begin{equation}
 a^2t+b^2t',\qquad b^2t+a^2t',\qquad ab(t-t').
\end{equation}
For $t=c+d\ph$ these are $c,c+d,d$, respectively. After multiplication of the vectors by $\sqrt2$, they therefore generate an even integral lattice. Its roots include $240$ distinct vectors. By the classification of simply laced root systems in rank at most eight this is $E_8$~\cite{CS}. Projection onto the first four coordinates gives $aU\cup bU$ in both constructions. We have drawn a further projection onto a Coxeter plane of $H_4$.

\subsection{Counting a single vector}\label{sub:theta}
For $z=(z_1,z_2)\in\HH^2$ put
\begin{equation}\label{eq:q}
 e_\alpha(z)=\exp\bigl(2\pi i(\kappa\alpha z_1+\kappa'\alpha'z_2)\bigr),
 \qquad \Theta_L(z)=\sum_{x\in L}e_{n(x)}(z).
\end{equation}
The choice of the generator of the inverse different fixes the indexing of all coefficients in this paper. The theta series of either module has parallel weight four for $\SL_2(\OO)$. We recall the argument with harmonic weights in Section~\ref{sec:moments}.

By Gundlach's theorem~\cite{Gun,Dur}, the ring of parallel integral weights is generated in weights $2,5,6,15$, with a relation in weight $30$. In particular the weight-four space has dimension one. Since both constant terms are one, the two series agree. More explicitly, the normalised Hilbert Eisenstein series gives
\begin{equation}\label{eq:r}
 r_{\G}(\alpha)=r_{\E}(\alpha)=r(\alpha)
   =240\sum_{\mathfrak a\mid(\alpha)}|\OO/\mathfrak a|^3
 \qquad(\alpha\gg0).
\end{equation}
Here the sum runs over integral ideal divisors. Indeed, the Fourier index is $\kappa\alpha$, so multiplication by the different gives the ideal $(\alpha)$. The common prefactor is fixed by the $240$ representations of one~\cite{Bru}. Only equality of the two series will be needed below.

\section{Two quasicrystals with the same powder diffraction}\label{sec:quasi}
A point on a sphere in one embedding has its conjugate on a sphere in the other embedding. This elementary fact allows us to use the same representation numbers twice, first at a fixed centre and then in an average over all centres.

\subsection{The window and the shells}
Equip the two real spaces $V,V'$ of $L$ with the metrics $B/2,B'/2$ and let $W_R$ be the closed ball of radius $R>0$ about zero in $V'$. Set
\begin{equation}\label{eq:cut}
 \mathcal L_L=\{(x,x'):x\in L\},\qquad
 \Lambda_L(R)=\{x\in L:x'\in W_R\}\subset V.
\end{equation}
Here and below we identify $L$ with its first projection. The diagonal image is a lattice in $V\oplus V'$ of rank sixteen. Both projections are one-to-one on it and have dense image, since $\OO$ is dense in either copy of $\R$. Thus \eqref{eq:cut} is a regular model set. There is no nonzero period. Indeed, the internal image of such a period would preserve the closure of the internal points, which is the bounded ball $W_R$.

The two diagonal lattices have the same covolume. In the coordinates
$(\sqrt{2\kappa}\,x,\sqrt{2\kappa'}\,x')$ the ordinary scalar product is \eqref{eq:integral}. Undoing the change of scale gives
\begin{equation}\label{eq:density}
 \operatorname{covol}(\mathcal L_L)=(4/5)^{-4},
 \qquad \dens(\Lambda_L(R))=(4/5)^4\vol(W_R).
\end{equation}
Boundary points are included throughout. They matter for counting about the origin, even though changing their convention has no effect on a frequency.

\begin{prop}\label{prop:radial}
For every $R>0$ the two sets $\Lambda_{\G}(R)$ and $\Lambda_{\E}(R)$ have the same number of points at each distance from the origin. They also have the same mean number of neighbours at each distance and the same rotationally averaged diffraction.
\end{prop}
\begin{proof}
At squared distance $\alpha\gg0$ the count about the origin is
\begin{equation}\label{eq:central}
 r(\alpha)\,{\bf1}_{\{\alpha'\le R^2\}} .
\end{equation}
All other positive squared distances give zero. To compute the average, take a fixed displacement $v\in L$. A point $x$ and its translate $x+v$ are both selected if and only if $x'\in W_R\cap(W_R-v')$. By uniform distribution in the window~\cite[Prop.~1]{DM} the frequency of this displacement, divided by the density of centres, is
\begin{equation}\label{eq:covario}
 g_R(v')=\frac{\vol(W_R\cap(W_R-v'))}{\vol W_R}.
\end{equation}
The ratio depends only on $|v'|$. Writing $g_R(s)$ for its value at length $s$, the mean number of neighbours at distance $\sqrt\alpha$ is therefore $r(\alpha)g_R(\sqrt{\alpha'})$.

Let $\gamma_L$ be the volume-averaged autocorrelation of the unit point masses on $\Lambda_L(R)$, and $\radial$ the average of all rotations with probability Haar measure. Each displacement contributes its per-centre frequency times the density in \eqref{eq:density}. Thus $\radial\gamma_{\G}=\radial\gamma_{\E}$, including the mass at zero. Fourier transformation commutes with the rotation average on tempered measures, and gives
\begin{equation}\label{eq:powder}
 \radial\widehat\gamma_{\G}=\radial\widehat\gamma_{\E}.
\end{equation}
This is the powder diffraction in the sense of~\cite{BFG}.
\end{proof}

For any $R>0$ choose $j$ with $\ph^{-j}<2R$. At distance $\ph^j$ the supports of the two autocorrelations are precisely the two unit shells dilated by $\ph^j$, since $g_R(\ph^{-j})>0$ and multiplication by $\ph^j$ is bijective on $L$. They are incongruent. Thus equality in \eqref{eq:powder} requires averaging over directions.

\subsection{The first triangle}
For a fixed unit vector $u$ count the unit vectors $v$ by $t=B(u,v)$. The entries for the icosian double follow by taking the first coordinate in $U$ and adding the second component at $t=0$. In the Coxeter case one may use the usual $E_8$ roots $\pm e_i\pm e_j$ and $(\pm1,\ldots,\pm1)/2$ with an even number of minus signs, divided by $\sqrt2$. Taking $u=(e_1+e_2)/\sqrt2$ gives Table~\ref{tab:angles}.

\begin{table}[htb]
\centering
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$t$&$2$&$\ph$&$1$&$\xi$&$0$&$-\xi$&$-1$&$-\ph$&$-2$\\
\midrule
$\G$&1&12&20&12&150&12&20&12&1\\
$\E$&1&0&56&0&126&0&56&0&1\\
\bottomrule
\end{tabular}
\par\vspace{5pt}
\caption{\emph{The two unit shells as seen from one of their vertices. The angle at the origin has cosine $t/2$.}}\label{tab:angles}
\end{table}

\begin{prop}\label{prop:triangle}
The triangle with sides $1,1,\xi$ has positive frequency in $\Lambda_{\G}(R)$ exactly when $R>\ph/2$. It does not occur in $\Lambda_{\E}(R)$ for any $R$. For every common window radius $R>0$ a dilation of this triangle by a power of $\ph$ distinguishes the two sets.
\end{prop}
\begin{proof}
Place the vertex opposite the short side at the origin by translation. The two displacements are unit vectors in $L$, and
\begin{equation}
 t=2-\xi^2=\ph .
\end{equation}
Table~\ref{tab:angles} gives $240\cdot12$ ordered pairs for $\G$ and none for $\E$. In the internal space the squared length of the base is $(\xi^2)'=\ph^2$. The angle between the unit sides is now $108^\circ$. The smallest ball containing the three internal points has its centre at the midpoint of the longest side and radius $\ph/2$, as shown in Figure~\ref{fig:two}. Indeed the third vertex is at distance $\sqrt{1-\ph^2/4}<\ph/2$ from the midpoint.

The frequency per centre of a particular ordered pair is the volume fraction of $W_R\cap(W_R-u')\cap(W_R-v')$~\cite{DM}. This intersection has positive volume exactly when $R>\ph/2$. At equality the two balls whose centres are farthest apart touch in a single point. Finally, multiplication by $\ph^j$ is a bijection of $L$ for every integer $j$. It multiplies all physical lengths by $\ph^j$ and all internal lengths by $\ph^{-j}$. Hence the threshold for the dilated triangle is $\ph^{1-j}/2$, as small as desired. Dividing by the same unit precludes any such triangle in $\E$.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=3.15cm,y=3.15cm,font=\small,line cap=round]
\begin{scope}[xshift=-3cm]
 \coordinate (P) at (0,0.951057);
 \coordinate (A) at (-0.309017,0); \coordinate (B) at (0.309017,0);
 \draw[semithick] (P)--node[left=2pt]{$1$}(A)--node[below=2pt]{$\ph^{-1}$}(B)--node[right=2pt]{$1$}(P);
 \draw (P)++(-108:.18) arc(-108:-72:.18);
 \node at (0,.66) {$36^\circ$};
 \foreach \z in {A,B,P}{\fill (\z) circle(.95pt);}
 \node at (0,-.31) {Physical space};
\end{scope}
\begin{scope}[xshift=2.2cm]
 \coordinate (P) at (0,.587785); \coordinate (A) at (-.809017,0); \coordinate (B) at (.809017,0);
 \draw[densely dashed,thin] (A) arc(180:0:.809017);
 \draw[semithick] (P)--node[above left=-1pt]{$1$}(A)--(B)--node[above right=-1pt]{$1$}(P);
 \draw (P)++(-144:.15) arc(-144:-36:.15);
 \node at (0,.32) {$108^\circ$};
 \fill (0,0) circle(.85pt);
 \foreach \z in {A,B,P}{\fill (\z) circle(.95pt);}
 \node[below=2pt] at (-.4045,0) {$\ph/2$}; \node[below=2pt] at (.4045,0) {$\ph/2$};
 \node at (0,-.31) {Internal space};
\end{scope}
\end{tikzpicture}
\caption{\emph{Conjugation acts on squared lengths. The two equal sides are unchanged. The base grows from $\ph^{-1}$ to $\ph$, and the dashed semicircle gives the least possible internal radius.}}\label{fig:two}
\end{figure}

For $R=1$ all $1\,440$ unordered pairs at $36^\circ$ in the unit shell of $\G$ occur about the origin. This integer counts occurrences at a particular centre. The average per centre involves the intersection of three balls, and is strictly smaller. In both sets the base length $\xi$ itself has positive mean multiplicity, since $\ph<2$ in \eqref{eq:covario}.

\section{Triangle moments and the discriminant form}\label{sec:moments}

Let a triangle be marked at one of its vertices. Translate this vertex to zero and call the other two vertices $x$ and $y$. Its squared side lengths $\alpha,\beta,\gamma$ determine the integer
\begin{equation}\label{eq:weight}
 w(x,y)=\N(\alpha+\beta-\gamma)=\N(B(x,y)).
\end{equation}
For two unit sides at $36^\circ$ the value is $-1$, whereas for an equilateral unit triangle it is $1$. Thus the first moment distinguishes even two triangles to which the second moment assigns the same weight. We shall see why only the second survives the passage to ordinary integral heights.

\subsection{The harmonic theta series}
We give the modular input, including the convention at the two real places. For a homogeneous polynomial $P$ over $K$, let $P'$ denote its conjugate on the second space. Harmonicity is understood with respect to the metric of $n$ at each place.

\begin{lem}\label{lem:harm}
For $L=\G,\E$ and $P$ harmonic of degree $d$ the function
\begin{equation}
 \Theta_{L,P}(z)=\sum_{x\in L}P(x)P'(x')e_{n(x)}(z)
\end{equation}
is a Hilbert modular form of parallel weight $4+d$ for $\SL_2(\OO)$. It is cuspidal if $d>0$.
\end{lem}
\begin{proof}
This is the spherical theta transformation~\cite[Thm.~5.22]{Dur}. For completeness, embed $L$ by $x\mapsto(\sqrt{2\kappa}\,x,\sqrt{2\kappa'}\,x')$ as in \eqref{eq:density}. The image is self-dual. Rescaling the variables of $P$ and $P'$ by the inverse factors preserves harmonicity. For the Fourier kernel $\exp(-2\pi i\inner{X}{Y})$, a harmonic homogeneous polynomial $H$ of degree $d$ on $\R^8$ satisfies
\begin{equation}
 \widehat{H(X)\exp(\pi i z |X|^2)}(Y)
       = (z/i)^{-4}z^{-d} H(Y)\exp(-\pi i |Y|^2/z).
\end{equation}
Applying this identity in both variables and using Poisson summation gives the inversion law with factor $(z_1z_2)^{4+d}$. Translation by $(b,b')$, $b\in\OO$, follows from $S(b\,n(x))\in\Z$. The ring $\OO$ is norm Euclidean, as is seen by rounding both coefficients in the basis $1,\ph$ and bounding the absolute norm of the error by $3/4$. Thus these transformations generate the group. The expansion at infinity has totally positive nonconstant indices. There is only one cusp, and its constant term vanishes for $d>0$.
\end{proof}

In particular the odd degree in a single real space causes no cancellation under $x\mapsto-x$. Both factors change sign. Under $x\mapsto\ph x$ their product is multiplied by $(-1)^d$. Replacing $\kappa$ by $1/(\ph\sqrt5)$ in \eqref{eq:q} amounts to reindexing by the unit square $\ph^2$ and has this same effect on the unnormalised series.

Denote the cusp forms of parallel weights five and six by $F_5,F_6$, respectively, with expansions
\begin{equation}\label{eq:forms}
 F_5=\sum_{\alpha\gg0}a_3(\alpha)e_\alpha,\qquad
 F_6=\sum_{\alpha\gg0}a_4(\alpha)e_\alpha,\qquad a_3(1)=a_4(1)=1.
\end{equation}
The subscripts refer to harmonic degrees on the \emph{single} icosian ring~\cite[Chap.~17]{Book}. Both spaces have dimension one by Gundlach's theorem. The following calculation fixes the normalisations.

\begin{lem}\label{lem:icosian}
For $s=B(x,1)$ on $\I$ one has
\begin{align}
 120a_3(\alpha)&=\sum_{x\in\I_\alpha}\N(s^3-2\alpha s),\label{eq:cubic}\\
 120a_4(\alpha)&=\sum_{x\in\I_\alpha}\N(s^4-3\alpha s^2+\alpha^2).\label{eq:quartic}
\end{align}
\end{lem}
\begin{proof}
The two polynomials obtained by replacing $\alpha$ by $n(x)$ are harmonic in four variables, as follows by differentiation with $s=2x_1$. They are the zonal harmonics of degrees three and four for the three-sphere in the normalisation of the Chebyshev polynomials of the second kind. For $\I$ the proof of Lemma~\ref{lem:harm} gives weight $2+d$, since the two factors $i^{-2}$ in the inversion law cancel. On the unit shell the frequencies of $|s|=2,\ph,1,\xi,0$ are $2,24,40,24,30$. For the cubic the corresponding norms of the polynomial are $16,1,1,1,0$, and for the quartic they are $25,0,1,0,1$. Both sums are $120$, which proves the assertion by dimension one. See also~\cite[Cor.~6.2]{Dur} for the weight-five construction.
\end{proof}

\subsection{Two independent shells}
For $\alpha,\beta\gg0$ let
\begin{equation}\label{eq:pairs}
 J_L(\alpha,\beta)=\sum_{x\in L_\alpha,\ y\in L_\beta} w(x,y),
 \qquad
 M_L(\alpha,\beta)=\sum_{x\in L_\alpha,\ y\in L_\beta} w(x,y)^2.
\end{equation}
At this stage all ordered pairs occur, including collinear pairs. We use sums throughout, without dividing by the sizes of the shells.

\begin{thm}\label{th:kernel}
The first moments and the difference of the second moments are given by
\begin{align}
 J_{\G}(\alpha,\beta)&=0,\qquad
 J_{\E}(\alpha,\beta)=28\,800\,a_3(\alpha)a_3(\beta),\label{eq:J}\\
 M_{\E}(\alpha,\beta)-M_{\G}(\alpha,\beta)
   &=5\,760\,a_4(\alpha)a_4(\beta).\label{eq:M}
\end{align}
More precisely, if $A(\alpha,\beta)=r(\alpha)r(\beta)\N(\alpha\beta)/4$, then
\begin{align}
 M_{\G}(\alpha,\beta)&=A(\alpha,\beta)+14\,400\,a_4(\alpha)a_4(\beta),\label{eq:MG}\\
 M_{\E}(\alpha,\beta)&=A(\alpha,\beta)+20\,160\,a_4(\alpha)a_4(\beta).\label{eq:MC}
\end{align}
\end{thm}
\begin{proof}
Write $t=B(x,y)$. The two polynomials
\begin{equation}\label{eq:P}
 P_1(x,y)=t,\qquad P_2(x,y)=t^2-\tfrac12 n(x)n(y)
\end{equation}
are symmetric and separately harmonic in the two vectors. For instance, for fixed $y$ the Laplacian in $x$ of $t^2$ is $8n(y)$. The same is true of $n(x)n(y)/2$ in dimension eight.

Let $K_{L,d}(\alpha,\beta)$ be the sum of $\N(P_d(x,y))$ over the two shells. Keep $\beta$ fixed and sum Lemma~\ref{lem:harm} over $y\in L_\beta$. The result is a cusp form of parallel weight $4+d$. For $d=1,2$ its coefficient at $\alpha$ is its coefficient at one times $a_{d+2}(\alpha)$. Interchanging $x$ and $y$ gives
\begin{equation}\label{eq:rankone}
 K_{L,d}(\alpha,\beta)
       =K_{L,d}(1,1)\,a_{d+2}(\alpha)a_{d+2}(\beta).
\end{equation}
This is the source of the rank-one property.

For $d=1$ the kernel is $J_L$. For $d=2$ expand the norm with $p=\alpha\beta$,
\begin{equation}
 \N(t^2-p/2)=\N(t)^2-\tfrac12(p't^2+p(t')^2)+\tfrac14\N(p).
\end{equation}
Equation~\eqref{eq:isotropic} gives $\sum_{x,y}t^2=r(\alpha)r(\beta)p/2$, and the second embedding gives its conjugate. Consequently
\begin{equation}\label{eq:centering}
 K_{L,2}(\alpha,\beta)=M_L(\alpha,\beta)-A(\alpha,\beta).
\end{equation}

It remains to evaluate two sums over the unit vectors. For fixed $u$ the norms of the five values $2,\ph,1,\xi,0$ of $|t|$ are $4,-1,1,-1,0$. From Table~\ref{tab:angles} we obtain
\begin{equation}\label{eq:constants}
\begin{array}{c|rrr}
 L &\displaystyle\sum_{v\in L_1}w(u,v)
   &\displaystyle\sum_{v\in L_1}w(u,v)^2
   &\displaystyle\sum_{v\in L_1}\N(P_2(u,v))\\[2pt]\hline
 \G &0&120&60\\
 \E &120&144&84
\end{array}
\end{equation}
where the last column subtracts $240/4$. Each entry must be multiplied by $240$ to sum over $u$. Substitution in \eqref{eq:rankone} proves all four identities.
\end{proof}

For a single marked unit $u_L\in L_1$ put
$M_L^u(\alpha)=\sum_{x\in L_\alpha}w(x,u_L)^2$. By transitivity of the unit shells we have in particular
\begin{equation}\label{eq:unitmoment}
 M_{\E}^u(\alpha)-M_{\G}^u(\alpha)=24a_4(\alpha).
\end{equation}
The two units may be chosen independently. The difference is already negative for $\alpha=3-\ph$, even though each summand in either order is nonnegative.

\subsection{The diagonal and the factor of two}
Diagonal restriction sends a cusp form of parallel weight $k$ to an elliptic cusp form of weight $2k$ and replaces $e_\alpha$ by $q^{S(\alpha)}$. There is no elliptic cusp form of weight ten for $\SL_2(\Z)$, and the space of weight twelve is spanned by $\Delta$~\cite{Bru}. The two height-one indices are $1$ and $\xi^2$. Multiplication by $\xi$ reverses the sign of the cubic weight in \eqref{eq:cubic} and preserves the quartic weight in \eqref{eq:quartic}. It follows that
\begin{equation}\label{eq:diag}
 F_5(z,z)=0,\qquad F_6(z,z)=2\Delta(z).
\end{equation}
Thus the first moment is lost on the diagonal, whereas
\begin{equation}\label{eq:suma}
 \sum_{\substack{\alpha\gg0\\ S(\alpha)=m}}a_4(\alpha)=2\tau(m).
\end{equation}

\begin{proof}[Proof of the identity in Theorem~\ref{th:main}]
Summing \eqref{eq:M} over $S(\alpha)=m$ and $S(\beta)=k$ gives $5\,760\cdot 2\tau(m)\cdot 2\tau(k)$. We must still remove the collinear pairs.

Suppose $y=\lambda x$, $x\ne0$. Then $\lambda=B(x,y)/(2\alpha)\in K$ and $\lambda^2=\beta/\alpha$. For either possible sign write $\lambda=c/d$ with coprime $c,d\in\OO$. The condition $x,\lambda x\in L$ is equivalent to $x\in dL$, by B\'ezout's identity. Thus the number of such pairs is $r_L(\alpha/d^2)$, understood as zero if the index is not integral. The weight $\N(2\lambda\alpha)^2$ is constant on these pairs. Their contributions cancel by \eqref{eq:r}, proving \eqref{eq:main}. The same cancellation applies to \eqref{eq:unitmoment}. Indeed, if $x=\lambda u_L\in L$, then $\lambda=B(x,u_L)/2\in K$ and $\lambda^2=n(x)\in\OO$, whence $\lambda\in\OO$ by integral closure.
\end{proof}

One can also see the weight twelve directly. With $y$ fixed, the product of the two real harmonic quadratics in \eqref{eq:P} is harmonic of degree four on the orthogonal sum of the two real spaces in \eqref{eq:integral}. The spherical theta series of this rank-sixteen lattice has weight $16/2+4=12$. Applying the argument in the other variable explains why two copies of $\Delta$ occur. Keeping the two embeddings apart gives the stronger identities \eqref{eq:J}--\eqref{eq:MC}.

\subsection{A derivative of the degree-two theta series}
The factorisation may be expressed directly in the variables of the degree-two series. Set $Z_i=\left(\begin{smallmatrix}z_i&v_i\\v_i&w_i\end{smallmatrix}\right)$ in the Siegel upper half-space of degree two for $i=1,2$, and put
\begin{equation}
 \Theta^{(2)}_L(Z_1,Z_2)
  =\sum_{x,y\in L} e_{n(x)}(z)e_{n(y)}(w)e_{B(x,y)}(v).
\end{equation}
Here $e_{B(x,y)}(v)$ means the exponential of \eqref{eq:q}, with $v$ allowed to be complex. The off-diagonal entry of the Euclidean Gram matrix is $B(x,y)/2$. The two symmetric positions give $B(x,y)$ in the exponent. If
\begin{equation}
 \Psi=\Theta_{\E}^{(2)}-\Theta_{\G}^{(2)},\qquad
 \mathcal D=\frac{\partial_{v_1}\partial_{v_2}}{(2\pi i)^2\kappa\kappa'},
\end{equation}
then $\Psi|_{v=0}=0$ and normal convergence gives
\begin{align}
 (\mathcal D\Psi)|_{v=0}&=28\,800 F_5(z)F_5(w),\\
 (\mathcal D^2\Psi)|_{v=0}&=5\,760 F_6(z)F_6(w).
\end{align}
The trace correction in \eqref{eq:centering} disappears in the difference. This accounts for the use of an ordinary derivative here. Compare the ultraspherical differential operator in the classical setting of~\cite[Sec.~1]{Heim}. These normalised mixed derivatives follow directly from the shell sums.

\section{Reading the coefficients in finite patches}\label{sec:finite}
A quasicrystal retains only some shells of the module. To recover the missing ones we enlarge the physical radius while keeping the window fixed.

\subsection{One representative of each orbit}
For every $\alpha\gg0$ choose the unique integer $j=j(\alpha)$ for which
\begin{equation}\label{eq:representative}
 \rho(\alpha)=\ph^{2j}\alpha,\qquad
 \ph^{-2}<\rho(\alpha)'\le1 .
\end{equation}
The half-open interval removes the ambiguity at a boundary. This choice places the whole $\rho(\alpha)$-shell in $\Lambda_L(1)$. Since $B(\ph^j x,\ph^k y)=\ph^{j+k}B(x,y)$, the first moment changes by $(-1)^{j+k}$ and the second moment stays unchanged. Positive dilation of the two vectors separately also preserves noncollinearity.

\begin{cor}\label{cor:finite}
Put $c=\ph\sqrt5/2$. For $m\ge1$ and $\lambda\gg0$ let
\begin{equation}
 h_m(\lambda)=\#\{\alpha\in\OO:\alpha\gg0,\ S(\alpha)=m,\
                                      \rho(\alpha)=\lambda\}.
\end{equation}
This integer is at most two. Fix any unit vector $u_L$ in each $\Lambda_L(1)$ and define the following sum in the centred patch of radius $cm$,
\begin{equation}\label{eq:finite}
 D_L(m)=
 \sum_{\substack{x\in\Lambda_L(1),\ 0<|x|\le cm\\
                   x\notin\R u_L}}
  h_m(|x|^2)\,\N\bigl(1+|x|^2-|x-u_L|^2\bigr)^2 .
\end{equation}
Then
\begin{equation}\label{eq:48}
 D_{\E}(m)-D_{\G}(m)=48\,\tau(m).
\end{equation}
\end{cor}
\begin{proof}
On the orbit of $\lambda$ the equation for the height has the form
$\kappa\lambda s+\kappa'\lambda'/s=m$ with $s=\ph^{2k}$, $k\in\Z$. This is a quadratic equation in $s$. Moreover
\begin{equation}\label{eq:bound}
 m^2=(\kappa\alpha+\kappa'\alpha')^2
       \geq 4\N(\alpha)/5,\qquad
 \rho(\alpha)=\frac{\N(\alpha)}{\rho(\alpha)'}
       <\ph^2\N(\alpha)\le c^2m^2 .
\end{equation}
Thus every required representative is present. Multiplication by $\ph^j$ changes neither the squared weight nor the condition $x\notin\R u_L$. Applying \eqref{eq:unitmoment} and the collinear cancellation, and then summing by \eqref{eq:suma}, proves \eqref{eq:48}. For the full sum \eqref{eq:marked} one uses both multiplicities $h_m,h_k$ and the same argument in the ball of radius $c\max(m,k)$. This proves the remaining assertion of Theorem~\ref{th:main}.
\end{proof}

The constant $c$ is sharp if every required orbit must be sampled. Indeed, \eqref{eq:representative} selects its shortest surviving radius. Put
\[
 t_j=\left\lfloor\frac{\ph^{2j-2}}{2+\ph}\right\rfloor+1,\qquad
 \alpha_j=t_j(3-\ph),\qquad m_j=S(\alpha_j)=2t_j.
\]
Then $\ph^{-2j}\alpha_j'$ tends to $\ph^{-2}$ from above, so $\rho(\alpha_j)=\ph^{2j}\alpha_j$ for large $j$. Since $\N(\alpha_j)=5t_j^2$, we have $\sqrt{\rho(\alpha_j)}/m_j\to c$.

To compute $h_m$ one enumerates the integers $b$ with $m^2-mb-b^2>0$. The input in \eqref{eq:finite} consists of exact distances, so conjugation is unambiguous.

\emph{A single quasicrystal suffices.} By \eqref{eq:MG}--\eqref{eq:MC} with $\beta=1$, transitivity and \eqref{eq:suma},
\begin{equation}\label{eq:one}
 \sum_{\lambda:\,h_m(\lambda)>0}h_m(\lambda)
 \left(M_L^u(\lambda)-\frac{r(\lambda)\N(\lambda)}4\right)
 =
 \begin{cases}
 120\,\tau(m)& L=\G,\\
 168\,\tau(m)& L=\E.
 \end{cases}
\end{equation}
Here collinear pairs are retained. The correction uses only the radial data.

\subsection{The coefficient at two}
Table~\ref{tab:patch} lists the nonzero shells up to radius $\sqrt{10}$ for the closed unit window. Writing $\alpha=a+b\ph$, we have $0<\alpha\le10$ and $0<\alpha'\le1$. Hence $b=(\alpha-\alpha')/\sqrt5$ is one of $0,1,2,3,4$, and each value allows just one $a$. With the origin each patch has $46\,561$ points, in agreement with~\cite[Chap.~13]{Book} for $\G$.

\begin{table}[htb]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$\alpha$ & $r(\alpha)$ & $M_{\G}^u$ & $M_{\E}^u$ &
 $(M_{\E}^u-M_{\G}^u)/24$ & $h_2$\\
\midrule
$1$          & $240$     & $120$     & $144$     & $1$   & $2$\\
$1+\ph$      & $240$     & $120$     & $144$     & $1$   & $0$\\
$2+2\ph$     & $15\,600$ & $16\,800$ & $17\,280$ & $20$  & $2$\\
$2+3\ph$     & $240$     & $120$     & $144$     & $1$   & $0$\\
$3+4\ph$     & $30\,240$ & $32\,400$ & $30\,240$ & $-90$ & $1$\\
\bottomrule
\end{tabular}
\par\vspace{5pt}
\caption{\emph{The two patches with a marked unit vector. The moments include collinear pairs, which cancel in their difference. The last column uses the representatives of \eqref{eq:representative}.}}\label{tab:patch}
\end{table}

The five indices of height two are $\ph^2,2,3-\ph,4-2\ph,\ph^{-4}$. In the order given, their representatives are $1,2+2\ph,3+4\ph,2+2\ph,1$. For example, $(3-\ph)\ph^4=3+4\ph$. Therefore
\begin{equation}\label{eq:minus24}
 2\tau(2)=2\cdot1+2\cdot20-90=-48 .
\end{equation}
The negative sign comes from one shell. Its two $30\,240$-point configurations give a difference of $-2\,160$. In $\G$ alone the left side of \eqref{eq:one} is $2\cdot60+2\cdot1\,200-5\,400=-2\,880$, again giving $-24$.

There is a second check involving two independently varying vectors. For $\alpha=2$ and $\beta=3-\ph$ the ordered sums in \eqref{eq:pairs} are
\begin{equation}
 M_{\E}=2\,322\,432\,000,\qquad M_{\G}=2\,332\,800\,000 .
\end{equation}
Their difference is $5\,760\cdot20\cdot(-90)$. Summing instead over all $25$ ordered pairs of height-two shells gives $23\,040\cdot(-24)^2=13\,271\,040$.

\subsection{Exact checks}
The program \texttt{verify.py} works in the basis $1,\xi$. Since $\OO^4\subset\I$, doubling \eqref{eq:basis} and reducing modulo two gives the code for $2\I$, generated by $(1,1,1,1)$ and $(0,1,\ph,\xi)$ over $\OO/2\OO$. For $\E$ we use $x=v+\xi w$ in standard $E_8$ coordinates, with norm half the sum of squares. Each doubled column has entries of the same parity with sum divisible by four.

For all $63$ indices up to height seven, the marked moments agree with \eqref{eq:cubic} and \eqref{eq:quartic}. The diagonal and each model in \eqref{eq:one} reproduce the first coefficients of \eqref{eq:delta},
\begin{equation}
 1,\ -24,\ 252,\ -1472,\ 4830,\ -6048,\ -16744 .
\end{equation}
The second calculation enumerates $61\,920$ vectors of height two in each order. Contracting the mixed coordinate moments of the two embeddings evaluates the sums over every pair of shells at this height. A direct double loop also checks the contraction on two $240$-point shells. None of the proofs depends on the enumeration.

\section{Configurations under inflation}\label{sec:higher}
For the centred patch we used one representative of an orbit. There is also a way to recover the representation numbers without singling out a centre. We give it for an arbitrary number of vectors.

Let $L$ be a free $\OO$-module of finite rank $d$ with a quadratic form over $K$ positive definite at both places. Let $W$ be a compact window of positive volume, equal to the closure of its interior, with boundary of measure zero. Write $\Lambda_L(W)$ for the associated model set. For a symmetric matrix $T$ over $K$ let $r_L(T)$ count ordered tuples $(x_1,\ldots,x_k)\in L^k$ with Euclidean Gram matrix $T$, so $T_{ij}=B(x_i,x_j)/2$. Repeated and zero vectors are allowed. The count is finite since the diagonal entries bound the vectors in both embeddings. For each centre $p\in\Lambda_L(W)$ count the tuples for which all $p+x_i$ belong to the same set. Denote the mean per centre, taken over expanding balls, by $F_{L,W}(T)$.

\begin{thm}\label{th:limit}
For every such $T$,
\begin{equation}\label{eq:limit}
 \lim_{j\to\infty}F_{L,W}(\ph^{2j}T)=r_L(T).
\end{equation}
If $W=W_R$ is a ball and $T$ is represented, put $D=\max_i\sqrt{T_{ii}'}$. Then
\begin{equation}\label{eq:rate}
 (1-D\ph^{-j}/R)_+^d\,r_L(T)
   \ \le\ F_{L,W_R}(\ph^{2j}T)\ \le\ r_L(T),
\end{equation}
where $s_+=\max(s,0)$. For a ball, the mean is the representation number times a factor determined entirely by $T'$, $j$ and $R$.
\end{thm}
\begin{proof}
The tuples with Gram matrix $\ph^{2j}T$ are precisely the $\ph^j$-multiples of those with Gram matrix $T$. For each of the latter the contribution to the mean is~\cite{DM}
\begin{equation}\label{eq:intersection}
 \frac{\vol\bigl(W\cap\bigcap_{i=1}^{k}(W-(\ph')^j x_i')\bigr)}{\vol W}.
\end{equation}
The missing volume is at most the sum of the volumes lost under the individual translations. Translation is continuous in $L^1$, so each loss tends to zero. This proves \eqref{eq:limit} by a finite sum.

For a ball, all internal tuples with Gram matrix $T'$ are related by orthogonal transformations, also when the matrix is singular. Their contributions are identical. If $D\ph^{-j}<R$, the intersection contains the ball of radius $R-D\ph^{-j}$ about zero. This proves the lower bound. The upper bound follows from containment in $W_R$.
\end{proof}

For $k=1$ the result recovers the coefficients of the single-vector theta series. For $k=2$ the three squared sides determine $T$, and \eqref{eq:limit} recovers the degree-two coefficients. In particular the ordered golden triangle gives the limit $2\,880$ for $\G$ and zero for $\E$. The mean here is taken first at each fixed scale. No interchange with a growing observation region is required.

\begin{cor}\label{cor:recognition}
Let $L_1,L_2$ be two such modules of rank $d$ with integral unimodular polar forms. If the per-centre means of all ordered $d$-tuples with prescribed Gram matrix agree for the associated model sets, then $L_1$ and $L_2$ are isometric over $\OO$. The two regular windows need not coincide.
\end{cor}
\begin{proof}
Use the Gram matrix of an $\OO$-basis of $L_1$ and its dilations in \eqref{eq:limit}. It has a representation in $L_2$. In a basis of $L_2$ the matrix $A$ of the representing vectors satisfies $A^{\mathsf t} B_2 A=B_1$ for the polar Gram matrices. Hence $(\det A)^2$ is a unit. The representing vectors form a basis.
\end{proof}

\section{Conclusions and future developments}
The angle of the pentagram singles out the icosian double. When all shapes are included at equal heights, the sum for the Coxeter order is at least as large as that for the double. Indeed, \eqref{eq:main} gives
\[
 \mathcal T_{\E}(m,m)-\mathcal T_{\G}(m,m)=23\,040\,\tau(m)^2\ge0 .
\]
Lehmer's question~\cite{Lehmer} about the nonvanishing of $\tau$ asks precisely whether this inequality between two sums of nonnegative triangle weights is always strict.

Can relations between shells reduce the radius needed in \eqref{eq:finite} if some orbits are omitted? In a different direction, what is the least dimension in which one triangle can separate two aperiodic model sets with equal powder diffraction for every common ball window?

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Codex GPT-6.3 Ultra following the specific requests of the Author.

\end{document}